\documentclass[11pt,letterpaper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathtools,amssymb,amsthm,microtype}
\usepackage[inner=1in,outer=1in,top=.9in,bottom=.9in]{geometry}
\usepackage{xcolor,tikz}
\definecolor{inkblue}{HTML}{244D68}
\usepackage[colorlinks=true,allcolors=inkblue]{hyperref}
\hypersetup{pdftitle={The minimum volume of a body of constant width with tetrahedral symmetry}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\sph}{\mathbb S^2}
\newcommand{\dd}{\,d}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\eps}{\varepsilon}
\newcommand{\av}{\overline w}
\newcommand{\hexref}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\allowdisplaybreaks[2]
\begin{document}

\title[Constant width and tetrahedral symmetry]{The minimum volume of a body of constant width with tetrahedral symmetry}
\date{December 16, 2026}
\thanks{\textit{Origin and curation.} The results of this note were obtained with AI assistance (ChatGPT, OpenAI). The prompts arose from discussions among Andrii Arman, Andriy Bondarenko, Andriy Prymak and Danylo Radchenko. The note is curated by Andriy Prymak.}
\begin{abstract}
Among the bodies of constant width two in $\mathbb{R}^3$ having the symmetries of a regular tetrahedron, the body $U_3$ of Arman, Bondarenko, Prymak and Radchenko is the unique volume minimizer up to congruence. In fact, it suffices to assume invariance under the rotations of the tetrahedron. This answers a question of the above authors in dimension three and rules out a conjecture of Danzer. We use Liu's measure on diameters to find a regular tetrahedron in a minimizer. We then compare its symmetric completions by studying the support function on a triangle of normal directions. The proof includes a computer-assisted verification of an integral inequality.
\end{abstract}
\maketitle

\section{Introduction and main result}

A convex body in $\R^n$ is a compact convex set with nonempty interior.
It has constant width $d$ if its orthogonal projection onto every line
has length $d$. The Blaschke--Lebesgue problem asks for the smallest
volume of such a body and for a description of the minimizers. In the
plane, Blaschke~\cite{Bla} and Lebesgue~\cite{Leb} showed that the
minimizer is the Reuleaux triangle. For general background we refer
to~\cite{MMO}.

Two different conjectures have been made concerning the answer in
$\R^3$. To describe the first one, take a regular tetrahedron
of edge length one and intersect the four unit balls centered at its
vertices. The resulting Reuleaux tetrahedron fails to have constant
width. For example, the midpoints of two opposite circular edges are
at distance greater than one. Meissner and Schilling~\cite{MS} showed
how to round one edge from each of the three opposite pairs to obtain
a body of constant width one. Up to congruence the three retained edges
either have a common endpoint or form a triangle. The two resulting
bodies have the same volume, and Bonnesen and Fenchel~\cite{BF}
conjectured that it is the smallest possible.

On the other hand, Danzer conjectured that a minimizer should have
the symmetries of a regular tetrahedron, see Kawohl and Weber~\cite{KW}
and the references in~\cite[p.~3]{ABPR}. Neither of Meissner's bodies
has these symmetries. One may take their Minkowski average, choosing
the retained edges of one body to be the rounded edges of the other.
This restores all the symmetries and preserves the width, but increases
the volume. How small can the volume be if we insist on keeping the
symmetries?

Arman, Bondarenko, Prymak and Radchenko~\cite{ABPR} considered the
analogous question in $\R^n$. They introduced the body $U_n$ of constant
width two as the orthogonal projection of the body $M_{n+1}$ constructed
in~\cite{ABNPR} onto the hyperplane perpendicular to $(1,\ldots,1)$.
It has all the symmetries of a regular $n$-simplex. The precise
description for $n=3$ is given in Section~\ref{sec:basic}.

\begin{theorem}\label{thm:main}
Let $K$ be a convex body of constant width $d$ in $\R^3$ invariant
under all rotations of some regular tetrahedron. Then
\[
 \vol(K)\ge (d/2)^3\vol(U_3)=0.420434242438\ldots\,d^3.
\]
Equality holds if and only if $K$ is congruent to $(d/2)U_3$.
\end{theorem}

In particular, the answer to \cite[Question~1.3]{ABPR} is affirmative
for $n=3$. That question requires the full group $S_4$, whereas
Theorem~\ref{thm:main} only requires its subgroup $A_4$ of order twelve.
The additional symmetries of a minimizer are thus a conclusion of the
theorem. The numerical value is taken from \cite[Theorem~1.2]{ABPR}.

\begin{corollary}\label{cor:danzer}
No volume minimizer among all bodies of a given constant width in
$\R^3$ has even the rotational symmetries of a regular tetrahedron.
\end{corollary}

Indeed, the volume of either Meissner body of width one is
\[
 V_M=\pi\left(\frac23-\frac{\sqrt3}{4}\arccos\frac13\right)
     =0.4198600459\ldots <\vol(U_3/2).
\]
We give elementary bounds proving the strict inequality in
Section~\ref{sec:basic}. Thus the conclusion concerning Danzer's
conjecture does not require identifying the unrestricted minimizers.

\subsection*{Other dimensions and related results}
Since $U_2$ is the Reuleaux triangle, the answer to
\cite[Question~1.3]{ABPR} is also affirmative for $n=2$.
It is negative in every dimension $n\ge4$. The situation in dimension
four is particularly interesting. Wang~\cite{W1} showed that $U_4$
has smaller volume than each of several natural examples of the same
width, including the bodies obtained from both Meissner bodies and
from $U_3$ by the dimension raising construction of Lachand-Robert
and Oudet~\cite{LO}. Nevertheless, Wang~\cite[Theorem~1.1]{W2}
found a volume decreasing deformation of $U_4$ preserving constant
width and all the symmetries of a regular $4$-simplex. The extension
by Prymak in \cite[Appendix~A, Theorem~A.1]{W2} gives the same
conclusion for each fixed $n\ge4$. Thus $U_n$ fails even to be a
local minimizer in the prescribed symmetry class for all these $n$.

For $n=3$, other examples having full tetrahedral symmetry include
Robert's body, a member of the family of peabodies~\cite{AMO}, and
the above average of Meissner's bodies. See \cite[Appendix~B]{ABPR}
for the volume of the latter. Mercado-Flores, Raggi and
Rold\'an-Pensado~\cite{MRR} obtained $U_3$ as the projection of a
different four-dimensional body of constant width. Their geometric
description exhibits its six elliptical edges. The volume of $U_3$
exceeds that of a Meissner body of the same width by less than
$0.137\%$~\cite{ABPR}. Both examples satisfy the necessary condition
of Anciaux and Guilfoyle~\cite{AG} on the principal curvatures of
smooth parts of the boundary of a local minimizer.

Much of the work on the unrestricted problem concerns Meissner
polyhedra. These bodies can be constructed from finite point sets
of diameter one with the maximum number of diameters, see Montejano
and Rold\'an-Pensado~\cite{MR}. The density of Meissner
polyhedra in the class of bodies of constant width one goes back
to Sallee~\cite{Salle}, see Hynd~\cite{Hynd} for a proof. Bogosel
expressed their volume in terms of the lengths of pairs of dual
edges and proved the conjecture for Meissner pyramids~\cite{Bog}.
He also showed that deleting a generating point with just two
diametrical neighbors cannot increase the least attainable area
for that generating set~\cite{Bog2}. Neither a dense family nor an
optimal choice of one edge from each dual pair automatically
respects a prescribed symmetry group.

For lower bounds in the unrestricted problem, see, e.g.,
Nishioka~\cite{Nish} and Jiang~\cite{Jiang}, who obtained
$4\pi/33$ and $1651/4000$, respectively, at width one.
A local result for each Meissner body, with a sharp estimate of
the volume excess in terms of the Hausdorff distance modulo rigid
motions, is given in~\cite{Local}. In a very recent preprint
Liu~\cite{Liu} announced a proof that the two Meissner bodies
are precisely the unrestricted minimizers. We make substantial
use of his method. We give the arguments needed here, since the
minimum in our problem is taken over a smaller class and a
variation used for the unrestricted problem need not be admissible.

\subsection*{The idea of the proof}
We separate two questions, as in the approach of Bogosel~\cite{Notes}
and Liu~\cite{Liu}. Must a minimizer contain the vertices of a regular
tetrahedron of edge length equal to the width? If it does, how should
we complete these four points to a body of constant width?

The symmetry assumption is quite helpful for the first question.
For width one we adapt Liu's first variation to obtain a measure on
ordered diameters. Its two marginals coincide. The local estimates
of Liu imply that some vertex carries a large amount of the marginal
measure compared with the area of its set of normals. By symmetry
the same is true of its entire orbit. We show that the orbit consists
of four points and carries more than half of the mass. Consequently
some diameter has both ends in the orbit. As the four points are
equidistant, this settles the first question.

For the second question the symmetry assumption creates a difficulty.
In the unrestricted problem one may keep one of two opposite edges
and round the other. A rotation of the tetrahedron interchanges these
edges. Thus neither choice is available. In the square of normal
directions corresponding to the two edges, constant width and
symmetry prescribe the support function on both diagonals. On the
triangle between them the support function of $U_3$ is constant on
each vertical section. The corresponding function of a competitor
is convex on that section and has the same endpoint values.
Its difference from the constant, taken with the appropriate sign,
is therefore a nonnegative concave function.

The difficulty is that this pointwise comparison alone does not
compare the volumes. A large slope at the end of a section could
give a term of the wrong sign. Convexity in the horizontal direction
then forces a substantial difference on other sections. We use this
observation at both ends, allowing the two slopes to be different.
In this way we reduce the comparison to an integral inequality
for piecewise linear concave functions of one variable. Its proof
is the only computer-assisted part of the argument. The complete
integer calculation is included in Appendix~\ref{sec:code}.

\section{The body \texorpdfstring{$U_3$}{U3} and two volume formulas}\label{sec:basic}

We identify $\R^3$ with the Euclidean space
\[
 E=\{u\in\R^4:u_1+u_2+u_3+u_4=0\}.
\]
Denote by $P$ the orthogonal projection onto $E$ and put
$p_i=\sqrt2 Pe_i$, $1\le i\le4$, where the $e_i$ are the standard
basis vectors. The $p_i$ form a regular tetrahedron of edge length
two. Permutations of the coordinates give its full symmetry group,
and even permutations give the rotations.

For a fixed tetrahedron, requiring invariance only under even
permutations gives a strictly larger class of bodies. For instance, on the unit sphere of $E$
consider
\[
 1+\eps\left(\sum_{i=1}^4 u_i^3\right)\prod_{i<j}(u_i-u_j).
\]
The perturbation is odd in $u$ and changes sign under an odd
permutation. For sufficiently small nonzero $\eps$ this is a support
function of constant width two, since the spherical Hessian plus
the function times the identity is positive definite.

For $z\in\R^4$ write $z_+$ and $z_-$ for the coordinatewise positive
parts of $z$ and $-z$, respectively. The construction
of~\cite{ABNPR,ABPR} gives
\[
 M_4=\{z\in\R^4: |z_+|^2+(|z_-|+\sqrt2)^2\le4\},
 \qquad U_3=PM_4.
\]
In particular, $p_i\in U_3$. For $u\in E$ its support function is
\begin{equation}\label{eq:h}
 h_0(u)=
 \begin{cases}
 \sqrt2\,|u_+|,& |u_+|\ge |u_-|,\\
 2|u|-\sqrt2\,|u_-|,& |u_+|\le |u_-|.
 \end{cases}
\end{equation}
Indeed, one has to maximize $a|u_+|+b|u_-|$ over $a,b\ge0$
with $a^2+(b+\sqrt2)^2\le4$. For $|u_-|\ge |u_+|$ the maximum
on the whole circle is admissible, and otherwise we take $b=0$.
In particular, $h_0(u)+h_0(-u)=2|u|$.

\subsection*{A comparison of the two volumes}
We record the elementary bounds
\begin{equation}\label{eq:coarse}
 8V_M<3.359<3.362<\vol(U_3)<3.368 .
\end{equation}
Put $\theta=\arcsin(1/3)=\arctan(1/\sqrt8)$. By the half-angle
identity and the substitution $x=u^2$, \cite[Theorem~1.2]{ABPR} gives
\[
 \vol(U_3)=\frac{4\pi}{3}(4-\sqrt6)+24(2-\sqrt2-\theta-I),
 \qquad
 I=\int_0^{1/3}\frac{(1+x)\arctan\sqrt x}{\sqrt{x}\sqrt{1-x^2}}\dd x .
\]
The alternating series for $(1+x)\arctan\sqrt{x}/\sqrt{x}$ bounds
this factor between $1+2x/3-2x^2/15$ and the same polynomial plus
$2x^3/35$. Integration gives
\[
 I_0\le I\le I_0+\frac{2}{35}\left(\frac23-\frac{38\sqrt2}{81}\right),
 \qquad I_0=\frac{14\theta}{15}+\frac23-\frac{58\sqrt2}{135}.
\]
Substitution, collecting the terms in $\sqrt2$, proves
\eqref{eq:coarse}. For example, one may use
$3.14159<\pi<3.14160$, $1.41421<\sqrt2<1.41422$,
$2.44948<\sqrt6<2.44949$, $\sqrt3>1.73205$ and
$0.33983<\theta<0.33984$. The last two bounds on $\theta$
follow by comparing the sine series at the endpoints with $1/3$.

\subsection*{Support functions}
Write $h$ for the positively homogeneous support function of a
body $K$ of constant width $d$. As $h(u)+h(-u)=d|u|$ is a sum of
two convex functions, their distributional Hessians off the origin
are nonnegative and locally bounded above by a multiple of the
identity. Thus $h$ is locally $C^{1,1}$ there. For $n\in\sph$ the
unique support point $X(n)=\nabla h(n)$ satisfies
\[
 X(n)-X(-n)=dn,\qquad
 Q(n)=\nabla^2_{\sph}h(n)+h(n)I,\qquad Q(n)+Q(-n)=dI
\]
with the identities concerning second derivatives understood almost
everywhere. We identify opposite tangent planes by translation.
The tangential differential of $X$ is $Q$ and $0\le Q\le dI$.
The area formula for $X$ gives the surface area measure
$\det Q\dd\sigma$, where $\sigma$ denotes spherical area. Indeed,
almost every boundary point has a unique outer unit normal.

We use Blaschke's identity at width one and the quadratic formula
of Anciaux and Guilfoyle~\cite{AG} at width two. With $A$ denoting
the surface area of $K$, these are
\begin{align}
 A &=2\vol(K)+2\pi/3 &&(d=1),\label{eq:B}\\
 \vol(K)&=\frac{4\pi}{3}-\frac12\int_{\sph} f(-\Delta_{\sph}-2)f\dd\sigma
 &&(d=2),\label{eq:volume}
\end{align}
where $f=h|_{\sph}-1$ in \eqref{eq:volume}.
For completeness, $\vol((1-t)K+t(-K))$ is a polynomial of degree
at most three, symmetric about $1/2$. For $d=1$ its derivative
at zero is $A-6\vol(K)$ by the first variation formula, and its
value at $1/2$ is $\pi/6$. This gives \eqref{eq:B}. For $d=2$
use the supports $1+tf$, $-1\le t\le1$. The volume is an even
polynomial of degree at most three, with derivative
\[
 \int_{\sph} f\det\big(I+t(\nabla^2_{\sph}f+fI)\big)\dd\sigma .
\]
Comparison of the linear terms in the derivative gives
\eqref{eq:volume}. See~\cite{Sch} for the mixed volume facts used here.

\section{Finding a tetrahedron in a minimizer}\label{sec:contain}

In this section the width is one. Put the center of the tetrahedron
at the origin and use the action of $A_4$ on $E$. By averaging the
orbit of an interior point we see that the origin is in the interior
of every admissible body. Hence all these bodies are contained in
the unit ball. Blaschke's selection theorem gives a minimizer $K$,
since constant width and invariance pass to limits and volume is
continuous. Put
\[
 \Gamma=\partial K,\qquad A=\operatorname{area}(\Gamma),\qquad T=2\pi-A.
\]
The only information about the value of the minimum needed in this
section is the following consequence of \eqref{eq:coarse} and \eqref{eq:B},
\begin{equation}\label{eq:threshold}
 A\le 2\vol(U_3/2)+2\pi/3<2.94,\qquad T/A>1.135 .
\end{equation}

\subsection*{A measure on diameters}
Suppose we move each $p\in\Gamma$ with velocity $v(p)$. To first
order only pairs at distance one can obstruct such a motion.
At a nonsmooth point it is useful to allow several velocities,
i.e., to replace $p$ by a small translated copy of a convex set.
The following version of \cite[Proposition~3.1]{Liu} gives an
inequality for arbitrary such fields even though $K$ minimizes
volume only in the invariant class.

\begin{lemma}\label{lem:pressure}
Let $\dd\omega(n)=\det(I-Q(n))\dd\sigma(n)$, $\nu=X_\#\omega$ and
$\mathcal D=\{(p,q)\in\Gamma^2:|p-q|=1\}$. There exists a positive
measure $\Lambda$ on $\mathcal D$ of mass $T$, invariant under
$A_4$ and under interchange of the endpoints, such that
\begin{equation}\label{eq:equil}
 \int_{\mathcal D}h_{W(p)}(p-q)\dd\Lambda(p,q)
 \ \ge\ \int_{\sph}h_{W(X(n))}(n)\dd\omega(n)
\end{equation}
for every Hausdorff-continuous family $W(p)$ of nonempty compact
convex sets. If $W(p)=\{v(p)\}$, equality holds, also for every
bounded Borel vector field $v$. Moreover, $\nu(\Gamma)=A$.
\end{lemma}

\begin{proof}
We follow Liu and indicate both places where averaging is needed.
Write $F(p,n)=h_{W(p)}(n)$,
\[
 DF(p,q)=F(p,p-q)+F(q,q-p)
\]
and let $L(F)$ denote the right hand side of \eqref{eq:equil}.
We first show that $DF\le0$ implies $L(F)\le0$.
Replace the sets $W(p)$ by the Minkowski averages of
$g^{-1}W(gp)$, $g\in A_4$. This preserves $DF\le0$ and the
value of $L(F)$, since $X$ is equivariant and $\omega$ is invariant.
We may therefore assume $W(gp)=gW(p)$.

For $\eps>0$ put $Y_\eps=\bigcup_{p\in\Gamma}(p+\eps W(p))$.
Then $\operatorname{diam}Y_\eps\le1+o(\eps)$. Indeed, along a
subsequence realizing the upper limit of the difference quotient,
the original endpoints of a maximizing pair converge, after further
selection, to a diameter pair. The corresponding velocities have
limits in the two prescribed sets. Differentiating the Euclidean
norm away from zero bounds the upper limit by $\max_{\mathcal D}DF$.

Divide $Y_\eps$ by $\max(1,\operatorname{diam}Y_\eps)$ and take
a completion of the resulting set to a body of constant width one.
Here we use the Euclidean completion theorem, see, e.g.,
\cite{MMO} or the proof of \cite[Proposition~3.1]{Liu}. Average
the images of this completion under $A_4$. All of them contain the
same scaled set. Hence so does their Minkowski average $C_\eps$,
which is now admissible. We have $h_{C_\eps}\ge h_K-O(\eps)$
on $\sph$, and the opposite inequality follows from constant width.
The radial functions $\rho_\eps$ and $\rho$ of $C_\eps$ and $K$
also differ by $O(\eps)$, as $K$ contains a ball about the origin.

For almost every $u\in\sph$, the point $\rho(u)u$ has a unique
outer unit normal $n$. Its diametrically opposite point is
$p=X(-n)=\rho(u)u-n$. For every $v\in W(p)$ the body $C_\eps$
contains $p+\eps v+o(\eps)$, with a uniform error. The projection
of the segment from this point to $\rho_\eps(u)u$ onto $n$ has
length at most one. Taking the infimum over $v\in W(p)$ gives
\[
 (\rho_\eps-\rho)(u)\,n\cdot u
 \le -\eps F(X(-n),-n)+o(\eps).
\]
Here $n\cdot u$ is bounded away from zero. Using the radial area
element $\rho^2\dd\sigma(u)/(n\cdot u)$ and the volume formula
$\vol(K)=\tfrac13\int_{\sph}\rho^3\dd\sigma$, we obtain
\[
 0\le\limsup_{\eps\downarrow0}
  \frac{\vol(C_\eps)-\vol(K)}{\eps}
 \le-\int_{\sph}F(X(-n),-n)\det Q(n)\dd\sigma(n)=-L(F).
\]
The last equality uses $Q(-n)=I-Q(n)$. It also follows that
$\omega$ is the reflection of the surface area measure, of mass $A$.

The dilation field $F_0(p,n)=p\cdot n$ satisfies $DF_0=1$ and
\[
 L(F_0)=\int_{\sph}(1-h(n))\det Q(n)\dd\sigma(n)
        =A-3\vol(K)=T/2
\]
by \eqref{eq:B}. Applying the implication just proved to
$F-(\max_{\mathcal D}DF)F_0$, which amounts to translating each
$W(p)$, we get $2L(F)\le T\max_{\mathcal D}DF$.

There is a probability measure $\lambda$ on $\mathcal D$ such that
$T\int DF\dd\lambda\ge2L(F)$ simultaneously for all $F$.
Indeed, for a finite collection $F_i$, consider the compact convex
set of vectors $(T\int DF_i\dd\lambda)_i$. If it misses the closed
orthant $\{z:z_i\ge2L(F_i)\}$, strict separation gives a nonnegative
linear combination of the $F_i$ violating the last bound. Such a
combination is again an allowed field by Minkowski addition.
Compactness of the probability measures gives the assertion for
all fields. Symmetrizing $T\lambda$ in the endpoints and averaging
over $A_4$ gives \eqref{eq:equil}. Testing both signs of continuous
vector fields yields equality of vector measures on $\Gamma$,
and hence equality for bounded Borel vector fields.
\end{proof}

\subsection*{An orbit carrying more than half of the mass}
Write $\eta$ for either marginal of $\Lambda$. For $p\in\Gamma$
let $N(p)=X^{-1}(p)$ be its set of outer unit normals. We call $p$
a vertex if $\Omega_p=\sigma(N(p))>0$. The vertices are at most
countable. Since $X$ is constant on $N(p)$, its differential
vanishes almost everywhere on this set, so $\nu(\{p\})=\Omega_p$.

\begin{lemma}\label{lem:local}
Off the vertices, $\eta\le1.135\nu$. At a vertex,
$\eta(\{p\})>1.135\Omega_p$ implies $\Omega_p>3/8$.
\end{lemma}

These are weaker forms of the local estimates in
\cite[Lemmas~3.2, 4.3 and 4.6]{Liu}. We give a proof in
Appendix~\ref{sec:pressure} to make clear that only
Lemma~\ref{lem:pressure} and the geometry of constant width are needed.

\begin{proposition}\label{prop:tet}
After possibly replacing $K$ by $-K$, it contains $p_i/2$,
$1\le i\le4$.
\end{proposition}

\begin{proof}
By \eqref{eq:threshold} and Lemma~\ref{lem:local} there is a
vertex $p$ with $\eta(\{p\})/\Omega_p\ge T/A$. Otherwise summing
over the vertices and adding the contribution of their complement
would give $\eta(\Gamma)<T$. The same ratio occurs at every point
of the orbit $H$ of $p$. In particular,
\[
 |H|\cdot 3/8<\nu(H)\le A<2.94.
\]
A nonzero vector in $E$ has $A_4$-orbit of size $4$, $6$ or $12$.
Indeed, if two coordinates agree, the stabilizer in $S_4$ contains an
odd permutation, so the two orbits coincide and one counts the
multiplicities. Otherwise the $A_4$-orbit has size twelve.

An orbit of size six consists of the permutations of $(b,b,-b,-b)$.
The half-turn $(12)(34)$ fixes this point and preserves its normal
cone. Averaging an interior normal with its rotated image and
normalizing gives an axial normal $n$ in the interior of the cone.
The average is nonzero since the cone is pointed. The half-turn
$(13)(24)$ sends $(p,n)$ to $(-p,-n)$, where we have chosen
$p=(b,b,-b,-b)$. Consequently, for all unit $u$ near $n$ we have
$X(u)=p$ and $X(-u)=-p$. This contradicts $X(u)-X(-u)=u$.

It follows that $H$ consists of the four permutations of
$(3b,-b,-b,-b)$. Now $\nu(H)>3/2>A/2$, whence
\[
 \eta(H)\ge (T/A)\nu(H)>T/2,\qquad
 \Lambda(H\times H)\ge 2\eta(H)-T>0 .
\]
Some two points of $H$ are therefore at distance one. All six
distances are equal, proving the assertion.
\end{proof}

\section{Completions of the tetrahedron}\label{sec:comparison}

We return to width two. A completion of $\{p_1,p_2,p_3,p_4\}$ is a
body of constant width two containing these four points. By
Proposition~\ref{prop:tet} it remains to prove the following result.

\begin{proposition}\label{prop:completion}
Among all $A_4$-invariant completions of $\{p_1,p_2,p_3,p_4\}$,
the unique one of minimum volume is $U_3$.
\end{proposition}

\subsection*{A square and its two diagonals}
Let $K$ be any such completion. If $u\in E$ has only one positive
coordinate, say $u_i$, then $h(u)=p_i\cdot u=h_0(u)$. Indeed,
$p_i-p_j$ are supporting directions at $p_i$, since $|p_i-p_j|=2$,
and $u$ is their nonnegative linear combination. Constant width
settles the case of only one negative coordinate. The remaining
directions have two positive and two negative coordinates. By an
even permutation we may put the two positive coordinates first.

We use the square of normal directions associated with two opposite
edges, as in \cite[Section~2]{Liu}. In the orthonormal basis
\[
 e'_1=\frac{(1,-1,0,0)}{\sqrt2},\qquad
 e'_2=\frac{(0,0,1,-1)}{\sqrt2},\qquad
 e'_3=\frac{(1,1,-1,-1)}2 ,
\]
the directions in question are positive multiples of
$n(x,y)=e'_3+xe'_1+ye'_2$, $|x|,|y|<a=1/\sqrt2$.
On the closed square put
\[
 g=g(x,y)=\sqrt{1+x^2+y^2},\qquad k(x)=\sqrt{1+x^2},
 \qquad t(x)=\sqrt{1+2x^2},
\]
\[
 F(x,y)=h(n(x,y)),\qquad G(x,y)=h(-n(x,y))=2g-F(x,y).
\]
Both $F$ and $G$ are convex and $C^{1,1}$. Applying $(12)(34)$
and $(14)(23)$, respectively, gives
\begin{equation}\label{eq:swap}
 F(-x,-y)=F(x,y),\qquad G(x,y)=F(y,x).
\end{equation}
Consequently $F(x,x)=F(x,-x)=t(x)$. On the triangle
\[
 \mathcal T=\{(x,y):|y|\le x\le a\}
\]
we have $h_0(n(x,y))=t(x)$ by \eqref{eq:h}. For $(x,y)\in\mathcal T$
put
\[
 w(x,y)=t(x)-F(x,y),\qquad f_*(x)=w(x,0),\qquad
 s_\pm(x)=\mp w_y(x,\pm x).
\]
For fixed $x$, $w(x,\cdot)$ is concave and vanishes at both ends.
In particular,
\begin{equation}\label{eq:basic}
 w\ge0,\qquad 0\le f_*(x)\le x\min\{s_+(x),s_-(x)\},
 \qquad w(a,y)=0 .
\end{equation}
The last equality follows from the already determined values on the
boundary of the square. Differentiating $w(x,\pm x)=0$ gives
\begin{equation}\label{eq:slope}
 G_x(x,\pm x)=w_x(x,\pm x)=s_\pm(x),
\end{equation}
since $2g_x(x,\pm x)=t'(x)$. This is the useful feature of the two
diagonals. A slope at the end of a vertical section also prescribes
the slope of a supporting line to $G$ in the horizontal direction.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=2.02, every node/.style={font=\small}]
\fill[inkblue!10] (0,0)--(1,1)--(1,-1)--cycle;
\draw (-1,-1) rectangle (1,1);
\draw (-1,-1)--(1,1) (-1,1)--(1,-1);
\draw[thin,gray] (-1,0)--(1,0) (0,-1)--(0,1);
\draw[very thick,inkblue] (.68,-.68)--(.68,.68);
\fill[inkblue] (.68,.68) circle(.022) (.68,-.68) circle(.022);
\node[above left] at (.68,.68) {$(x,x)$};
\node[below left] at (.68,-.68) {$(x,-x)$};
\node at (.84,.31) {$\mathcal T$};
\node[above] at (1,1) {$(a,a)$};
\node[below left] at (0,0) {$0$};
\begin{scope}[xshift=1.65cm]
\fill[inkblue!10] (0,0)--(1,1)--(1,-1)--cycle;
\draw (0,0)--(1,1)--(1,-1)--cycle;
\draw[dashed,gray] (.76,-.76)--(.76,.76);
\draw[very thick,inkblue,->] (.36,.36)--(.76,.36);
\draw[very thick,inkblue,->] (.36,-.36)--(.76,-.36);
\draw[inkblue,dotted] (.76,.36)--(1,.36) (.76,-.36)--(1,-.36);
\fill[inkblue] (.36,.36) circle(.022) (.36,-.36) circle(.022);
\node[above left] at (.36,.36) {$(y,y)$};
\node[below left] at (.36,-.36) {$(y,-y)$};
\node[right] at (1,.36) {$(a,y)$};
\node[right] at (1,-.36) {$(a,-y)$};
\node[below] at (.76,0) {$x$};
\end{scope}
\end{tikzpicture}
\caption{On the left, a vertical section has both endpoints on the
diagonals. On the right, the two supporting lines starting at
$(y,\pm y)$ give estimates at $(x,\pm y)$ for every $x>y$.}
\label{fig:square}
\end{figure}

\subsection*{The contribution of a vertical section}
To use \eqref{eq:volume} write $\xi=(x,y)^{\mathsf T}$,
$B=(I+\xi\xi^{\mathsf T})/g^3$, and $B:H=\tr(BH)$ for symmetric
matrices. We claim that
\begin{equation}\label{eq:gap}
 J:=\frac{\vol(K)-\vol(U_3)}{24}
   =\frac12\int_{\mathcal T}w\big(B:D^2G-B_{11}t''(x)\big)\dd x\dd y.
\end{equation}
Indeed, put $f_0=h_0|_{\sph}-1$. By self-adjointness, the volume
difference is one half the integral of
$(f_0-f)(-\Delta_{\sph}-2)(f_0+f)$. On $\mathcal T$ we have
$f_0-f=w/g$ and $f_0+f=(t-G)/g$. For a homogeneous function of
degree one with chart value $H$, the operator $\Delta_{\sph}+2$
acting on $H/g$ gives $g(I+\xi\xi^{\mathsf T}):D^2H$. To see this,
take the Euclidean Laplacian of $zH(x/z,y/z)$ at $z=1$ and use
homogeneity. The area element on the sphere is $g^{-3}\dd x\dd y$.

The six choices of the positive coordinates give equal integrals
by transitivity of $A_4$ on pairs. In each square, simultaneous
change of signs and interchange of $x,y$ give four equal integrals.
Indeed, the latter transformation is induced by a rotation followed
by the antipodal map, and each of the two factors changes sign
under that map. This proves \eqref{eq:gap}. The boundaries have
area zero and all the second derivatives used here are locally
bounded weak derivatives.

Since $D^2G\ge0$, taking the Schur complement of $B_{11}$ gives
\[
 B:D^2G\ge\frac{\det B}{B_{11}}G_{yy}
 =\frac{G_{yy}}{gk(x)^2},\qquad
 G_{yy}=\frac{2k(x)^2}{g^3}+w_{yy}.
\]
Using $t''(x)=2/t(x)^3$, $w_{yy}\le0$ and $g\ge k(x)$, we get
\[
 w\big(B:D^2G-B_{11}t''(x)\big)
 \ge\frac{1}{k(x)^3}\big(D(x,y)w+ww_{yy}\big),
\]
where
\begin{equation}\label{eq:D}
 D(x,y)=\frac{2k(x)^3}{g^4}\left(1-\frac{k(x)^2g}{t(x)^3}\right).
\end{equation}
Integration by parts on $[-x,x]$ replaces $ww_{yy}$ by $-w_y^2$
under the integral. We now estimate the loss from this term.

\begin{lemma}\label{lem:secants}
For $0<x\le a$,
\[
 \int_{-x}^x w_y(x,y)^2\dd y
     \le 2f_*(x)\max\{s_+(x),s_-(x)\}.
\]
\end{lemma}

\begin{proof}
Suppress $x$ and put $c=w_y(x,0)$. Concavity gives $|xc|\le f_*$ by comparing with the two chords from the midpoint.
The derivative takes values in $[-s_+,c]$ on $[0,x]$ and in
$[c,s_-]$ on $[-x,0]$. Bound the square of the derivative by the
secant to $u^2$ on each of these intervals, i.e., use
$u^2\le(l+r)u-lr$ for $l\le u\le r$. Integrating and adding we get
\[
 \int_{-x}^x w_y^2\dd y\le(s_++s_-)f_*+xc(s_+-s_-)
 \le 2f_*\max\{s_+,s_-\}.\qedhere
\]
\end{proof}

With full tetrahedral symmetry $w(x,y)=w(x,-y)$ and the two slopes
are equal. Lemma~\ref{lem:secants} is useful precisely because we do
not assume this. Put
\[
 \av(x,y)=\frac{w(x,y)+w(x,-y)}2,\qquad
 s(x)=\max\{s_+(x),s_-(x)\}.
\]
As $D$ is even in $y$, we have obtained
\begin{equation}\label{eq:first}
 J\ge\int_0^a\frac{1}{k(x)^3}
 \left(\int_0^x D(x,y)\av(x,y)\dd y-s(x)f_*(x)\right)\dd x .
\end{equation}

\subsection*{How a large slope affects other sections}
For $0\le y<x\le a$ set
\begin{equation}\label{eq:b}
 b(x,y)=\frac{2g(x,y)-t(x)-t(y)}{x-y}
 =\frac{4(x-y)(x+y)^2}{(2g(x,y)+t(x)+t(y))(t(x)+t(y))^2}
\end{equation}
and let $b(y,y)=0$. For fixed $y$, the numerator of the first
quotient and its derivative in $x$ vanish at $x=y$. Its second
derivative is
\[
 2(1+y^2)/g^3-2/t(x)^3\ge0 ,
\]
since $g(x,y)\le t(x)$. Hence the secant slope $b(x,y)$ is
nonnegative and nondecreasing in $x$.

At $(y,\pm y)$ the value of $G$ is $t(y)$ and its first partial
derivative is $s_\pm(y)$ by \eqref{eq:slope}. Thus
$G(x,\pm y)\ge t(y)+(x-y)s_\pm(y)$, see Figure~\ref{fig:square}.
Substituting $G=2g-t+w$ and using $w\ge0$ gives
\begin{equation}\label{eq:transport}
 w(x,\pm y)\ge(x-y)\big(s_\pm(y)-b(x,y)\big)_+,
 \qquad s_\pm(y)\le S(y):=b(a,y).
\end{equation}
Here $u_+=\max(u,0)$ for a scalar $u$. For the second inequality
use $w(a,\pm y)=0$ if $y<a$, and $s_\pm(a)=0$.

We wish to use \eqref{eq:transport} to absorb the term $sf_*$
in \eqref{eq:first}. Solving for the slope introduces a factor
$1/(x-y)$. We therefore use only the part $y<mx$, with
$m=39/50$. The value of $m$ is chosen for the estimate in
Lemma~\ref{lem:scalar}. Put
\begin{equation}\label{eq:ell}
 p(x)=b(\min\{x/m,a\},x),\qquad
 \ell(x)=2p(x)-\frac{p(x)^2}{2S(x)-p(x)}\quad(0\le x<a)
\end{equation}
and $\ell(a)=0$. We have $0\le p\le S$ and $\ell\ge p$.

\begin{lemma}\label{lem:split}
For every $x\in[0,a]$,
\begin{equation}\label{eq:split}
 s f_*\le\ell f_*+\frac{x}{2}
   \big((s_+-p)_+^2+(s_--p)_+^2\big).
\end{equation}
\end{lemma}

\begin{proof}
We may suppose $s>\ell$. Put $u=\max\{p,\min(s_+,s_-)\}$ and
$\delta=p^2/(2S-p)$. Then $f_*\le xu$ by \eqref{eq:basic}.
Completing the square we have
\begin{align*}
 (s-p)^2+(u-p)^2-2u(s-\ell)
 &=(u-s+p-\delta)^2+p^2-\delta(2s-2p+\delta)\\
 &\ge p^2-\delta(2S-p)=0,
\end{align*}
where we used $s\le S$ and $\delta\le p$. This proves \eqref{eq:split}.
\end{proof}

For $0<y<ma$ integrate the derivative of
$(s_\pm(y)-b(x,y))_+^2$ in $x$ from $y/m$ to $a$. In view of
\eqref{eq:transport} we obtain
\begin{align*}
 (s_\pm(y)-p(y))_+^2
 &=2\int_{y/m}^a b_x(x,y)(s_\pm(y)-b(x,y))_+\dd x\\
 &\le2\int_{y/m}^a b_x(x,y)\frac{w(x,\pm y)}{x-y}\dd x .
\end{align*}
For $y\ge ma$ the left hand side vanishes. Average these bounds,
multiply by $y/k(y)^3$ and integrate in $y$. Interchanging the
order of integration by Tonelli's theorem and using
\eqref{eq:first} and \eqref{eq:split} gives
\begin{equation}\label{eq:master}
 J\ge\int_0^a\frac{1}{k(x)^3}
 \left(\int_0^x (D-M)(x,y)\av(x,y)\dd y-\ell(x)f_*(x)\right)\dd x ,
\end{equation}
where
\[
 M(x,y)=
 \begin{cases}
 \displaystyle\frac{2y}{x-y}
   \left(\frac{k(x)}{k(y)}\right)^3 b_x(x,y),&0\le y<mx,\\[4pt]
 0,&mx\le y\le x .
 \end{cases}
\]

\subsection*{Reduction to piecewise linear functions}
There is no need to estimate the last integral for a general
concave function. Indeed, let
\[
 P_v(z)=\min\left\{1,\frac{1-z}{1-v}\right\},\qquad
 0\le v<1,\quad 0\le z\le1,\qquad P_1\equiv1 .
\]
For fixed $x>0$ put $W(z)=\av(x,xz)$. This is a concave
$C^{1,1}$ function with $W'(0)=0$, $W(1)=0$. It follows that
\begin{equation}\label{eq:profile}
 W(z)=\int_0^1 P_v(z)(1-v)(-W''(v))\dd v .
\end{equation}
Indeed, the derivative on either side is $\int_0^z W''(v)\dd v$
and both sides vanish at one. In particular, the nonnegative
measure in \eqref{eq:profile} has mass $W(0)=f_*(x)$.

\begin{lemma}\label{lem:scalar}
For $0<x\le a$ and $0\le v\le1$,
\begin{equation}\label{eq:key}
 \int_0^1 \frac{D(x,xz)-M(x,xz)}{x^2}P_v(z)\dd z
       -\frac{\ell(x)}{x^3}>\frac1{100}.
\end{equation}
\end{lemma}

We prove the lemma in the next section.

\begin{proof}[Proof of Proposition~\ref{prop:completion} and Theorem~\ref{thm:main}]
Integrate \eqref{eq:key} against the measure in \eqref{eq:profile}
and multiply by $x^3$. Making the change of variables $y=xz$
and applying \eqref{eq:master} gives
\[
 \vol(K)-\vol(U_3)\ge\frac{24}{100}
 \int_0^a\frac{x^3 f_*(x)}{(1+x^2)^{3/2}}\dd x .
\]
In the case of equality of the two volumes, $f_*$ vanishes
identically by continuity. Since $w(x,\cdot)$ is nonnegative and
concave on $[-x,x]$ and vanishes at its midpoint, it is zero
throughout this interval. Thus $h=h_0$ on $\mathcal T$ in the
coordinates of our chart. By \eqref{eq:swap}, constant width and
the already determined directions, $h=h_0$ everywhere. This proves
Proposition~\ref{prop:completion}. Applying Proposition~\ref{prop:tet}
to a minimizer at width one and rescaling proves the theorem.
\end{proof}

\section{Proof of the integral inequality}\label{sec:cert}

We give a finite verification of Lemma~\ref{lem:scalar}. There is
a useful simplification. Once we have lower bounds for the kernel
on intervals in $z$, it suffices to test finitely many values of
$v$ \emph{exactly}. This follows from linearity in $1/(1-v)$
between consecutive breakpoints.

\subsection*{Removing the powers of \texorpdfstring{$x$}{x}}
Write $r=x/a$, $q=x^2=r^2/2$, $z=y/x$ and put
\[
 K_0=\sqrt{1+q},\quad L_0=\sqrt{1+qz^2},\quad
 H=\sqrt{1+q+qz^2},\quad T_0=\sqrt{1+2q},\quad U=\sqrt{1+2qz^2}.
\]
Let $E_0=T_0+U$, $C=2H+E_0$ and $A_0=4(1+z)/(CE_0^2)$.
By \eqref{eq:b}, differentiating first with respect to $x$ with
$y$ fixed and only then putting $y=xz$, we obtain
\begin{align*}
 \Phi(q,z)&=\frac{b(x,xz)}{x^3}=A_0(1-z^2),\\
 \Psi(q,z)&=\frac{b_x(x,xz)}{x^2}
 =A_0\left[3-z-q(1-z^2)\left(\frac{2/H+2/T_0}{C}
             +\frac{4}{T_0 E_0}\right)\right].
\end{align*}
Now $(D(x,xz)-M(x,xz))/x^2=D_0(q,z)-M_0(q,z)$, where
\begin{align*}
 D_0(q,z)&=\frac{2K_0^3\big(3-z^2+(9-2z^2)q+(7-z^2)q^2\big)}
 {H^4 T_0^3(T_0^3+K_0^2 H)},\\
 M_0(q,z)&=
 \begin{cases}
 \displaystyle\frac{2z}{1-z}
             \left(\frac{K_0}{L_0}\right)^3\Psi(q,z),&z<m,\\[3pt]
 0,&z\ge m.
 \end{cases}
\end{align*}
For $D_0$ use \eqref{eq:D} and expand $(T_0^6-K_0^4H^2)/q$.
Put $P=m^{-3}\Phi(q/m^2,m)$ and $F_1=\Phi(1/2,r)$.
Since $S(x)/x^3=F_1/r^3$, \eqref{eq:ell} gives
\[
 L(r):=\frac{\ell(x)}{x^3}=
 \begin{cases}
 \displaystyle 2P-\frac{P^2r^3}{2F_1-Pr^3},&0\le r<m,\\[5pt]
 F_1/r^3,&m\le r\le1.
 \end{cases}
\]
The right hand sides extend to $r=0$, and the two expressions
for $L$ agree at $m$.

\subsection*{The finite set of inequalities}
Divide $[0,1]$ into $R=200$ equal intervals for $r$ and $N=400$
equal intervals for $z$. Both subdivisions have $m$ as an endpoint.
Fix one interval for $r$ and let $h$ be an upper bound for $L$
on it. With $z_j=j/N$, let $c_j$ be a lower bound for $D_0-M_0$
on the corresponding rectangle with $z_j<z<z_{j+1}$. The value at
a jump does not affect the integral. As $P_v$ is nonincreasing,
a positive $c_j$ can be used with the value of $P_v$ at the right
endpoint and a negative one with the value at the left endpoint.
Consequently the left hand side of \eqref{eq:key} is at least
\begin{equation}\label{eq:sum}
 \frac1N\sum_{j=0}^{N-1}e_jP_v(z_j)-h,\qquad
 e_j=\max(c_{j-1},0)+\min(c_j,0),\quad c_{-1}=0 .
\end{equation}
We dropped the nonnegative contribution at $z_N=1$.

For $v<1$ each summand is piecewise linear in $\lambda=1/(1-v)$
with its only possible breakpoint at $N/(N-j)$. For $\lambda\ge N$
the sum is constant and agrees with the value at $v=1$.
It therefore suffices to take $v=i/N$, $0\le i<N$. In this case
\eqref{eq:sum} becomes
\begin{equation}\label{eq:finite}
 \frac{(N-i)\sum_{j<i}e_j+\sum_{j=i}^{N-1}(N-j)e_j}{N(N-i)}-h .
\end{equation}

For completeness, the listing in Appendix~\ref{sec:code} gives all
details of the arithmetic. Each endpoint is represented by an integer
in units of $10^{-14}$. Sums and differences are exact. Products
and quotients of nonnegative intervals use integer division rounded
outwards, with a check on the signs. For a square root, if the
endpoint is $b/10^{14}$, use the integer $u$ with
$u^2\le 10^{14}b<(u+1)^2$ for a lower endpoint and $u+1$ for
an upper endpoint. These inequalities are checked in the calculation.

The smallest of the $RN=80\,000$ lower bounds in
\eqref{eq:finite}, rounded down in the same units, is
\[
 \frac{1\,324\,115\,018\,513}{10^{14}}>\frac1{100}.
\]
It occurs on $138/200\le r\le139/200$ at $i=298$.
This proves Lemma~\ref{lem:scalar}.\hfill$\square$

\subsection*{The case of full tetrahedral symmetry}
It is worth pointing out what simplifies in the original question
of~\cite{ABPR}. In this case the transposition $(34)$ makes
$w(x,\cdot)$ even, so $w=\av$, $s_+=s_-=s$ and $w_y(x,0)=0$.
On $0\le y\le x$ we have $-s\le w_y\le0$, which gives
$\int_0^x w_y^2\dd y\le sf_*$ directly. We may also replace $\ell$
in \eqref{eq:split} by the smaller quantity $\ell_0=2p-p^2/S$
with $\ell_0(a)=0$. Indeed, if $s>\ell_0$, then
\[
 (s-\ell_0)f_*\le xs(s-\ell_0)\le x(s-p)^2
\]
by $s\le S$. All subsequent estimates remain valid with $\ell_0$.
In this case one can take $1/25$ in \eqref{eq:key}. Replacing
$2F_1-Pr^3$ by $F_1$ in the first branch of $L$, the minimum
in the calculation above, rounded down, is
$4\,271\,731\,816\,691/10^{14}$ at indices $(142,298)$.
To check this with the same listing, set \texttt{const d = F;}
in \texttt{local} and replace both occurrences of \texttt{100n}
in the comparison by \texttt{25n}.

\appendix
\section{Two local estimates for the measure on diameters}\label{sec:pressure}

We prove Lemma~\ref{lem:local}, following the parametrization of
normal arcs and the triangular interpolation in Sections~3 and~4
of~\cite{Liu}. Only the inequalities of Lemma~\ref{lem:pressure}
will be used concerning the minimizer. The width is one.

Each $N(p)$ is spherically convex and has angular diameter at most
$\pi/3$. Indeed, $n\in N(p)$ if and only if $p-n\in K$ for
$n\in\sph$, and any two points of $K$ are at distance at most one.
There are three possibilities for $N(p)$. It is a singleton, a
nontrivial great-circle arc, or a set of positive spherical area.
By Lemma~\ref{lem:pressure},
\begin{equation}\label{eq:vec}
 \int_{\mathcal D}v(p)\cdot(p-q)\dd\Lambda
   =\int_{\sph}v(X(n))\cdot n\dd\omega(n)
\end{equation}
for every bounded Borel vector field $v$. On the first set of
points, test with the unique normal multiplied by the indicator of
any Borel subset to get $\eta=\nu$. In the second case one normal
can no longer be used for all the diameters from $p$, but it suffices
to average a simple function along the arc.

\subsection*{Normal arcs}
Let the length of the arc be $2\alpha$, let $n_c$ be its midpoint and
measure angular arclength $t$ from there, $-\alpha\le t\le\alpha$.
In \eqref{eq:vec} use $v(p)=n_c/\cos\alpha$ on an arbitrary Borel
set of such points, and zero elsewhere. Its scalar product with a
normal on the arc equals $A(t)=\cos t/\cos\alpha\ge1$. Thus the
left hand side bounds the $\eta$-measure of this set from above.
We need an upper bound on the average of $A(t)$ with respect to
$\omega$ along the arcs.

Here are details of the change of variables, cf.~\cite[(3.11)]{Liu}.
All the sets of points under consideration are Borel. Indeed, the
normal graph is compact, and the conditions that the fiber contains
two distinct or three linearly independent vectors can each be
expressed as a countable union of compact projections. On an arc the
endpoints are the unique farthest pair. They can be ordered measurably,
for example by lexicographic order and the Borel inverse theorem.

Use countably many rotated gnomonic charts with rational $s_0$ and
$\delta>0$. In such a chart unit vectors are represented by
$(s,z,1)/|(s,z,1)|$ and great circles are represented by straight
lines. Assign each arc to the first chart and strip in which its
whole image is bounded and crosses both lines $s=s_0\pm\delta$
strictly, with prescribed integer bounds on the coordinates and
slope. A countable dense set of rotations and all integer bounds
suffice. These are Borel tests on the endpoints.

In one such family let $y$ be the height at $s_0$. The segments
are disjoint, so $y$ determines the segment and also the point
$P(y)$ of the boundary. Write
\[
 a(s,y)=(s,y+(s-s_0)c(y),1),\qquad n=a/|a|,\qquad X(n)=P(y).
\]
The allowed $y$ form a Borel set, since one can test the assigned
family of $X(n(s_0,y))$. Preservation of the order of the segments
at $s_0\pm\delta$ implies $|c(y)-c(y')|\le |y-y'|/\delta$.
Also $P$ is Lipschitz, by its expression at $s=s_0$. Extend both
maps to Lipschitz maps on an interval. In applying the area formula
we restrict to the Borel domain of the actual segments, on which
$(s,y)\mapsto n$ is one-to-one.

Put $D=|a|$, $C=|a\times(1,c,0)|$ and $M=1+(s-s_0)c'(y)$.
For fixed $s$, heights are increasing on the set of segments reaching
$s$. Differentiation at density points and Fubini's theorem give
$M\ge0$ almost everywhere. Since $M$ is affine in $s$ with value one
at $s_0$, it is positive almost everywhere. The area Jacobian is
$M/D^3$, and $|n_s|=C/D^2$. Passing to arclength along each arc gives
\[
 \dd\sigma=J(t,y)\dd t\dd y,\qquad J=\frac{M}{CD}.
\]
For almost every fixed $y$, $C$ is independent of $s$ and $M/D$ is
a linear functional of $n$. Hence $J$ is a linear combination of
$\cos t$ and $\sin t$. By the area formula and positivity of the
Jacobian we may differentiate $X(n)=P(y)$ almost everywhere on
the domain, using its density points. This gives $Qn_s=0$ and
$Qn_y=P'(y)$. The component of $n_y$ perpendicular to $n_s$ in
the tangent plane has length $J$, by the Jacobian formula.
Consequently the other eigenvalue of $Q$ is $V/J$, $V=|P'(y)|$,
and
\[
 \dd\omega=(J-V)\dd t\dd y,\qquad J\ge V .
\]
The endpoint graphs have area zero by Fubini and the Lipschitz area
formula. Continuity in $t$ extends $J\ge V$ to the endpoints of
almost every arc.

Since $A(t)$ is even, only the even part of $J-V$ matters. It is
\[
 V(A(t)-1)+(c_0-V)A(t),\qquad c_0=\tfrac12(J(-\alpha,y)+J(\alpha,y)).
\]
Both coefficients are nonnegative. Put $I_j=\int_{-\alpha}^\alpha
A(t)^j\dd t$. The two possible averages, for the weights $A$ and
$A-1$, are bounded using $I_1=2\tan\alpha$,
$I_2=\alpha\sec^2\alpha+\tan\alpha$ and Cauchy--Schwarz,
\[
 \frac{I_2}{I_1}\le\frac{I_2-I_1}{I_1-2\alpha}
 =\frac{\alpha\tan^2\alpha}{2(\tan\alpha-\alpha)}-\frac12
 \le\frac{2\pi-3\sqrt3}{3(2\sqrt3-\pi)}<1.124.
\]
For the last inequality take $\alpha=\pi/6$. Indeed, if
$f(\alpha)=\tan\alpha-\alpha$, the coefficients of its power
series are nonnegative by the differential equation for tangent.
Then $\alpha f'/f$ is the mean degree with weights proportional to
the terms of the series, and its derivative with respect to
$\log\alpha$ is the variance. This proves the required estimate
on each family and hence on the complement of the vertices.

\subsection*{A vertex with a large ratio}
For a vertex $p$, put $D=N(p)$, $\Omega=\sigma(D)$.
Let $\mu$ be the image of $\Lambda|_{\{p\}\times\Gamma}$ under
$(p,q)\mapsto p-q$. It is supported on $D$ and has mass
$\eta(\{p\})$. In \eqref{eq:equil} take a fixed compact convex
set $W$ multiplied by continuous functions with values in $[0,1]$
converging pointwise to $\mathbf1_{\{p\}}$. As $Q=0$ almost
everywhere on $D$, this gives
$\int h_W\dd\mu\ge\int_D h_W\dd\sigma$. Set
\[
 F(n)=\inf\{v\cdot n:v\cdot u\ge1\text{ for all }u\in D\}.
\]
For any $u_0\in D$ the vector $2u_0$ is feasible. In particular
$1\le F\le2$ on $D$. Intersect the feasible set with closed balls about zero of radii increasing from two to
infinity. For $W$ take the reflection of each resulting compact
set in the origin. Bounded convergence gives
\begin{equation}\label{eq:vertex}
 \eta(\{p\})\le\int_D F\dd\mu\le\int_D F\dd\sigma .
\end{equation}

The point of using $F$ is that for finitely many constraints the
last integral can be estimated one spherical triangle at a time.
Take nested finite samples with dense union in $D$, beginning
with three independent points. Impose only the sampled constraints,
restrict the resulting infimum to their spherical convex hull and
extend by zero elsewhere. These functions converge to $F$ at
interior points of $D$. Indeed, by gnomonic projection any such
point eventually belongs to the interior of a finite hull. Feasible
vectors of value at most three at that point are then uniformly
bounded. Otherwise a normalized subsequence would give a nonzero linear functional nonnegative on the finite hull and zero
at an interior point. Compactness and density now give convergence. The functions
are bounded by two and are at least one on their hulls, by taking
positive combinations of unit vectors. Since the boundary of $D$
has area zero, the integrals converge.

Project to the plane $u_0\cdot x=1$ by $n\mapsto n/(u_0\cdot n)$.
After division by $u_0\cdot n$ the finite infimum is the least
concave majorant of the heights $1/(u_0\cdot n_i)$ at the projected
sample points, being the infimum of the affine majorants of these
data. Triangulating the upper faces of their lifted convex hull and
projecting back gives spherical triangles. On each triangle the
finite infimum is the restriction of a linear function taking value
one at all three vertices. Thus if $\eta(\{p\})>B\Omega$ with
$B=227/200$, by \eqref{eq:vertex} one of these triangles has mean
interpolated value greater than $B$.

Let its vertices be $n_1,n_2,n_3$, its squared chord lengths
$t_{ij}=|n_i-n_j|^2\le1$ and $\Delta=|\det(n_1,n_2,n_3)|$.
On the simplex $\lambda_i\ge0$, $\sum\lambda_i=1$, put
$X=\sum_{i<j}t_{ij}\lambda_i\lambda_j$. Then
$|\sum\lambda_i n_i|^2=1-X$. The map
$\lambda\mapsto(\sum\lambda_i n_i)/\sqrt{1-X}$ has area density
$\Delta(1-X)^{-3/2}$ with respect to $\dd\lambda_1\dd\lambda_2$,
as follows by taking the scalar triple product of the image and
its two partial derivatives. The interpolant is $(1-X)^{-1/2}$.
Consequently
\[
 0<\mathcal J(t)=\int F_B(X)\dd\lambda_1\dd\lambda_2,\qquad
 F_B(X)=(1-X)^{-2}-B(1-X)^{-3/2}.
\]
On $0\le X\le1/3$, $F_B$ is increasing and convex. Hence on the
unit cube of squared chord lengths $\mathcal J$ is increasing in
each variable, convex and symmetric. If $\sum t_{ij}\le2+4/9$,
increase the sum to $2+4/9$ inside that cube. The resulting slice
is the convex hull of the permutations of $(1,1,4/9)$.
It follows that $\mathcal J(t)\le\mathcal J(1,1,4/9)$.

To see that the latter number is negative, note that
\[
 F_B(X)\le -0.135+0.30X+0.875X^2+3X^3\qquad(0\le X\le1/3).
\]
Indeed the Taylor coefficients of positive degree are positive,
since $(j+1)j!/(3/2)_j$ increases with $j$ and already exceeds
$B$ at $j=1$. Here $(3/2)_j$ is the rising factorial.
The constant, linear and quadratic coefficients are
$-0.135,0.2975,0.871875$, respectively.
After subtracting these terms, the remainder divided by $X^3$
is increasing and at $1/3$ is less than three by direct substitution.
For $(1,1,4/9)$, integrating $1,X,X^2,X^3$ over the simplex gives,
respectively,
\[
 \frac12,\quad\frac{11}{108},\quad\frac{331}{14580},\quad
 \frac{1087}{204120},
\]
by the formula $\int\lambda_1^i\lambda_2^j\lambda_3^k
\dd\lambda_1\dd\lambda_2=i!j!k!/(i+j+k+2)!$. The integral of
the displayed cubic is less than $-0.001$.

Thus $q=\sum t_{ij}-2>4/9$. The Gram matrix is a convex
combination of the matrices corresponding to the permutations
of $(1,1,q)$, all positive definite with determinant $q(3-q)/4$.
Concavity of the logarithm of the determinant gives
$\Delta\ge\sqrt{q(3-q)}/2$. The solid angle formula~\cite{OS}
now yields
\[
 \Omega\ge2\arctan\frac{2\Delta}{6-q}
 \ge2\arctan\frac{\sqrt{q(3-q)}}{6-q}
 >2\arctan\frac{\sqrt{23}}{25}>\frac38 .
\]
Here we used $4/9<q\le1$ and $\arctan u\ge u-u^3/3$ for $u\ge0$.
This proves Lemma~\ref{lem:local}.\hfill$\square$

\section{Verification of the finite inequalities}\label{sec:code}

Here is the full calculation for \eqref{eq:finite}. The listing
can be copied from the \LaTeX{} source into \texttt{verify.js} and
run with \texttt{node verify.js}. No packages are needed.
The suffix \texttt{n} denotes an arbitrary precision integer.
The variables \texttt{head} and \texttt{tail} are the two sums
in the numerator of \eqref{eq:finite}, in units of $10^{-14}$,
before multiplication of the first sum by $N-i$. The comparison
with $1/100$ is made by cross multiplication before rounding.
The output gives the smallest integer lower bound in these units
and the two indices, starting with zero.

\begingroup
\footnotesize
\begin{verbatim}
"use strict";
const B = 10n**14n, R = 200n, N = 400n;
function check(ok) { if (!ok) throw Error("failed"); }
function box(i,n) {
  check(B%n==0n);
  return [B*i/n,B*(i+1n)/n];
}
const point = n => [n*B,n*B];
const one = point(1n), two = point(2n), half = [B/2n,B/2n];
const m = [39n*B/50n,39n*B/50n];
const add = (...xs) => xs.reduce(([a,b],[c,d])=>[a+c,b+d]);
const sub = ([a,b],[c,d]) => [a-d,b-c];
const up = (a,b) => (a+b-1n)/b;
function mul(...xs) {
  return xs.reduce(([a,b],[c,d])=>{
    check(a>=0n && c>=0n);
    return [a*c/B,up(b*d,B)];
  });
}
function div([a,b],[c,d]) {
  check(a>=0n && c>0n);
  return [a*B/d,up(b*B,c)];
}
function root(a) {
  let x = 2n*B;
  const y = B*a;
  check(0n<y && y<=x*x);
  while (x*x>y) x = (x+y/x)/2n;
  check(y<(x+1n)**2n);
  return x;
}
const sqrt = ([a,b]) => [root(a),root(b)+1n];
const sq = x => mul(x,x), cube = x => mul(x,x,x);
function terms(q,z) {
  const Z = sq(z);
  const H = sqrt(add(one,q,mul(q,Z)));
  const T = sqrt(add(one,mul(two,q)));
  const U = sqrt(add(one,mul(two,q,Z)));
  const E = add(T,U), C = add(mul(two,H),E);
  const A = div(mul(point(4n),add(one,z)),mul(C,sq(E)));
  return {Z,H,T,E,C,A};
}
function phi(q,z) {
  return mul(terms(q,z).A,sub(one,sq(z)));
}
function local(r,q) {
  const F = phi(half,r);
  if (r[0]>=m[1]) return div(F,cube(r));
  check(r[1]<=m[0]);
  const P = div(phi(div(q,sq(m)),m),cube(m));
  const d = sub(mul(two,F),mul(P,cube(r)));
  return sub(mul(two,P),div(mul(sq(P),cube(r)),d));
}
function lower(q,z) {
  const {Z,H,T,E,C,A} = terms(q,z);
  const K = sqrt(add(one,q)), L = sqrt(add(one,mul(q,Z)));
  const p = add(sub(point(3n),Z),
                mul(q,sub(point(9n),mul(two,Z))),
                mul(sq(q),sub(point(7n),Z)));
  const D = div(mul(two,cube(K),p),
     mul(sq(sq(H)),cube(T),add(cube(T),mul(sq(K),H))));
  if (z[0]>=m[1]) return D[0];
  check(z[1]<=m[0]);
  const u = add(div(add(div(two,H),div(two,T)),C),
                div(point(4n),mul(T,E)));
  const psi = mul(A,sub(sub(point(3n),z),
                         mul(q,sub(one,Z),u)));
  const M = mul(div(mul(two,z),sub(one,z)),cube(div(K,L)),psi);
  return D[0]-M[1];
}
let best = B, where;
for (let k=0n;k<R;k++) {
  const r=box(k,R), q=mul(half,sq(r)), h=local(r,q)[1];
  const e=Array(Number(N+1n)).fill(0n);
  for (let j=0n;j<N;j++) {
    const c=lower(q,box(j,N));
    e[c>=0n ? j+1n : j]+=c;
  }
  let tail=0n, head=0n;
  for (let j=0n;j<N;j++) tail+=e[j]*(N-j);
  for (let i=0n;i<N;i++) {
    const num=head*(N-i)+tail, den=N*(N-i);
    check(100n*num>den*(100n*h+B));
    const b=num/den-h;
    if (b<best) { best=b; where=[k,i]; }
    head+=e[i];
    tail-=e[i]*(N-i);
  }
}
console.log(best,where);
\end{verbatim}
\endgroup

\end{document}